\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,top=1in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Sharp Success Bounds for Monotone Real Circuits Refuting Random 3-CNFs at Fixed Clause Density},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Circuit complexity of one-sided approximation of unsatisfiability},
  pdfkeywords={monotone real circuits, random 3-CNF, unsatisfiability, circuit lower bounds}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathcal C}
\newcommand{\sol}{\operatorname{Sol}}
\newcommand{\unsat}{\mathrm{UNSAT}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\title{Sharp Success Bounds for Monotone Real Circuits\\
Refuting Random 3-CNFs at Fixed Clause Density}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
By projecting joint solutions at each gate, we show that searching
for eight-clause trees is optimal to first order among sound
monotone real circuits of size at most \(2^s\) on random 3-CNFs
at fixed density \(\Delta>0\). Here \(s=c_\Delta n^{1/5}/\log n\)
for some \(c_\Delta>0\). For a uniform set of \(\lceil\Delta n\rceil\)
signed clauses on triples of distinct variables in \([n]\), the maximum
unconditional success probability is \((3\Delta/4)^8 n^{-9}(1+O_\Delta(1/n))\).
A polynomial-size monotone Boolean circuit attains the leading term
by testing the path clauses of all complete binary trees of depth
three on seven distinct variables. Allowing two siblings to share
a variable increases success by \(\Theta_\Delta(n^{-10})\), the
optimal order of gain.

Circuits read clause indicators, use arbitrary binary monotone real
gates and accept by threshold. Soundness requires rejection of every
satisfiable formula at every clause count. Comparison with a
larger planted formula shows that each sound circuit in this size
range has probability at most \(2^{-s}\) of accepting an input with
no unsatisfiable subformula of at most \(\lceil s\rceil\) clauses.
This answers the one-sided approximation question of Hrube\v{s}
and Pudl\'ak at width three.
For fixed \(k\ge3\) and \(0<\rho<k-1\), constant success on
\(t\le n^{k-1-\rho}\) random \(k\)-clauses requires stretched-exponential
size. The bounds also hold for independent draws recorded by presence.
\end{abstract}

\section{Introduction}

The expected number of solutions to \(6n\) random 3-clauses on \(n\)
variables is at most \([2(7/8)^6]^n=o(1)\). Almost every formula
is unsatisfiable, yet the estimate gives no way to decide a given
input. How often can a single sound monotone real circuit recognize
such a contradiction while rejecting every satisfiable formula?

One certificate comes from a complete binary decision tree of depth
three with distinct variables at its seven internal nodes. Each path
gives the clause falsified by its three answers. Every assignment
follows a path, so the eight clauses form a contradiction. For each
of the \(n(n-1)\cdots(n-6)\) labellings, all eight occur with
probability asymptotic to \((6n/(8\binom n3))^8\). Pairwise
intersections contribute a lower-order term (Section~\ref{sec:cores}),
so a polynomial-size search succeeds with probability asymptotic to
\((9/2)^8n^{-9}\). For some \(c>0\), even a sound monotone real circuit
of size \(2^{c n^{1/5}/\log n}\) gains at most \(O(n^{-10})\) over this test.

Two path clauses illustrate why the upper bound needs joint projection.
For \(w\vee u_0\vee v_0\) and \(\neg w\vee u_1\vee v_1\), forgetting the
root \(w\) separately allows all sixteen settings of the other variables.
Only fifteen extend to a \emph{joint} solution, since the all-zero
setting forces opposite values of \(w\).

\subsection*{The one-sided approximation problem}

Hrube\v{s} and Pudl\'ak~\cite[pp.~123, 129--130]{HP} asked for
superpolynomial lower bounds at constant width for one-sided
approximation of \(\unsat_{k,n}\). In the formulation preceding
their Theorem~4, a circuit fixed before sampling must reject every
satisfiable input and accept a prescribed fraction of random inputs.
For an individual unsatisfiable formula, the AND of its clause
indicators is already a sound test accepting all its supersets.

For an integer \(k\ge3\), the set \(\C\) of signed clauses on \(k\)
distinct variables from \([n]=\{1,\ldots,n\}\) has cardinality
\(N=2^k\binom nk\). We identify each formula with its clause set
and its presence vector in \(\{0,1\}^{\C}\). The random formula
\(A\) is either a uniform \(t\)-subset of \(\C\) or the presence
set of \(t\) independent uniform draws. Success is measured over
the full distribution of \(A\), without conditioning on
unsatisfiability.

In a monotone real circuit \(G\)~\cite{Pudlak}, leaves are clause
indicators or real constants and gates compute arbitrary
coordinatewise nondecreasing functions \(g:\R^2\to\R\). The circuit
accepts when \(G(A)\ge z\) for a real threshold \(z\). Size counts
each node of the directed acyclic graph once, including leaves.
The circuit, constants and threshold may depend on the parameters,
with no uniformity, precision or computability restriction. Minimum
and maximum implement Boolean AND and OR, and thresholding costs
at most one extra gate if a Boolean output is required.

A circuit is \emph{sound} if it rejects every satisfiable formula
at every clause count. Restricting this requirement to the slice
of \(t\) distinct clauses would allow exact recognition of
\(\unsat_{k,n}\) there with \(O(N)\) nodes. This follows from
Rosenbloom's observation on slice functions (\emph{Information
Processing Letters}~61, 161--164, 1997). Indeed, the indicators
\(y_0,\ldots,y_{N-1}\) determine the pair
\[
 u(y)=\sum_{i=0}^{N-1}2^i y_i,\qquad
 v(y)=\sum_{i=0}^{N-1}(2^N-2^i)y_i .
\]
Both sums have positive coefficients and linear-size monotone
circuits. On the slice, \(u\) distinguishes the inputs while
\(u+v=t2^N\) is constant. The images thus form an antichain in
\(\R^2\), where a single monotone gate realizes any classification
by indicating the upward closure of the accepting images.

For fixed \(0<\epsilon<1\), \(n\le t\le N^{1-\epsilon}\) and
sufficiently large \(k\le\log n\), Theorem~4 of~\cite{HP} gives
a bound of \(n^{2^{\Omega(k)}}\), superpolynomial for growing \(k\).
At fixed width the exponent in the first term of their minimum on
page~129 stays bounded. In this regime we can determine the optimal
success probability to first order. Let \(\mathcal U_r\) denote the
event that \(A\) contains an unsatisfiable subformula with at most
\(r\) clauses. We write \((u)_j=u(u-1)\cdots(u-j+1)\) and use
base-two logarithms unless indicated.

\begin{theorem}[Optimal success to first order]\label{thm:optimal}
Fix \(k\ge3\) and put \(q=2^k\). There is a constant \(C=C_k\)
such that for sufficiently large \(n\) and integers \(r,t\) with
\begin{equation}\label{eq:range}
 r\ge C\log n,\qquad
 q\le t\le
 \frac{n^{k-1}}{C r^{2k-1}(\log n)^{k-1}(\log r)^k},
\end{equation}
the maximum acceptance probability among sound circuits of size
at most \(2^r\) is
\begin{equation}\label{eq:opt}
 (n)_{q-1}\frac{(t)_q}{(N)_q}
 \left(1+O_k\left(\frac1n+\frac{t}{n^{k-1}}\right)\right).
\end{equation}
The same estimate holds for monotone Boolean circuits. Every such
sound real circuit satisfies
\(\Pr[G(A)\ge z,\ \mathcal U_r^c]\le 2^{-r}\).
\end{theorem}

For distinct clauses the main term is the expected number of
complete depth-\(k\) trees. Each of the \((n)_{q-1}\) injective labellings
gives \(q\) path clauses, present together with probability
\((t)_q/(N)_q\). At width three and \(t=\lceil\Delta n\rceil\)
for fixed \(\Delta>0\), the range includes
\(r=\lceil c_\Delta n^{1/5}/\log n\rceil\)
for a sufficiently small \(c_\Delta>0\). Since \(N\sim4n^3/3\),
the leading term in~\eqref{eq:opt} is \((3\Delta/4)^8 n^{-9}\).
The tree test fits the size bound even before rounding the
exponent. For each sound circuit within the bound, the probability
that it accepts \emph{and} the tree test rejects is \(O_\Delta(n^{-10})\).
Allowing one pair of siblings to share a variable attains this
order of gain in polynomial size (Section~\ref{sec:cores}). These
additional contradictions still have only eight clauses. The much
smaller error \(2^{-r}\) concerns acceptance outside \(\mathcal U_r\).

For fixed \(k\) and \(0<\rho<k-1\), the choice
\(r=\lfloor c_k n^{\rho/(2k-1)}/\log n\rfloor\) works throughout
\(q\le t\le n^{k-1-\rho}\) for small enough \(c_k>0\). If \(t<q\),
the subcubes excluded by the clauses cannot cover the cube, so
success is zero.

As in the opening example, the union bound over assignments gives
\(\Pr[A\text{ is satisfiable}]\le 2^n(1-2^{-k})^t\) in either model.
Thus for \(t=\lceil\Delta n\rceil\) with
\(\Delta>\ln 2/[-\ln(1-2^{-k})]\), almost every formula is
unsatisfiable. At lower densities constant success may be impossible
even without a size bound. The partition certificates of~\cite{HP}
concern a different input space, and unrestricted polynomial-time
refutation in the sense of Feige~\cite{Feige} lies outside our scope.

\subsection*{Comparison with planted formulas}

Away from \(\mathcal U_r\) we compare \(A\) with a larger satisfiable
formula. A uniform assignment \(x\) satisfies a set \(B_x\) of
\((1-2^{-k})N\) clauses. The circuit sees only a uniform \(M\)-subset
\(D\) of \(B_x\). The comparison allows the circuit to err on \(D\).

\begin{theorem}[Distributional comparison]\label{thm:comparison}
For fixed \(k\ge3\) there is a constant \(C_0=C_0(k)\) such that,
for sufficiently large \(n\), if \(r\ge C_0\log n\), \(t\ge1\)
and the integer parameters satisfy
\begin{equation}\label{eq:window}
 C_0 t r^{k+1}(\log n)(\log r)^k\le M
 \le \frac{n^{k-1}}{C_0(r\log n)^{k-2}},
\end{equation}
then every circuit of size at most \(2^r\) and every real
threshold satisfy
\begin{equation}\label{eq:comparison}
 \Pr[G(A)\ge z,\ \mathcal U_r^c]\le \Pr[G(D)\ge z]+2^{-r}.
\end{equation}
\end{theorem}

In particular, rejection of all satisfiable formulas of size \(M\)
suffices for the upper bound in Theorem~\ref{thm:optimal} whenever
\(M\) lies in~\eqref{eq:window}. Averaging gives the same comparison
for input-independent random choices of circuit and threshold,
provided every choice meets the size bound. For example, with
\(M=\lfloor n^{k-1-\varepsilon}\rfloor\), \(t\le n^{k-1-2\varepsilon}\)
and \(0<\varepsilon<1/2\), one can take \(r=\lfloor n^a\rfloor\)
for every \(0<a<\varepsilon/(k+1)\).

As in~\cite[Theorem~4]{HP}, a common random formula \(H\) of size
\(M\), the \emph{host}, supplies both inputs. Thinning \(H\) to a
uniform \(t\)-subset gives \(A\) in the distinct-clause model.
Adding uniformly chosen unused clauses of \(B_x\) to \(H\cap B_x\)
until it has size \(M\) gives \(D\).

Thinning allows one witness on the assignment side to outweigh
\emph{all} witnesses on the formula side. For a fixed host we
approximate the circuit by a list of terms. Each term has a score
and a satisfiable set \(F\) of at most \(r\) clauses. It offers its
score on \(A\) if \(F\subseteq A\), and on \(x\) if the values of \(x\)
on some designated variables of \(F\) extend to a solution of \(F\).
Each test takes the largest score offered.

Suppose the shortest term of score at least \(z\) has \(j_0\ge1\)
clauses. On the assignment side, agreement with one solution on
at most \(kj_0\) variables suffices to reach \(z\), with probability
at least \(2^{-kj_0}\). On the formula side, a given \(j\)-clause
set survives with probability at most \((t/M)^j\). If there are
at most \(B^j\) terms of each size \(j\), the probability that any
term reaches \(z\) is at most \(\sum_{j=j_0}^r(Bt/M)^j\), hence at
most \(2^{-kj_0}\) for \(Bt/M\) sufficiently small.

Maintaining this count through a gate is harder. Mohamed's ordered
closure for unique 3-SAT~\cite[Theorem~3.1 and Lemma~3.2]{Mohamed}
compares a positive test with containment in a uniform random subset.
Here a single assignment determines all the satisfied clauses.
The opposite root literals illustrate why combining two terms
requires the projection of their joint solutions. In a typical
host, for each set of at most \(kr\) retained variables, a small
set of clauses determines this projection for every small subformula
(Section~\ref{sec:host}). This lets us count the partners of a term
by the number of \emph{new} clauses they contribute
(Section~\ref{sec:count}) and shorten lists in score order with
controlled error (Section~\ref{sec:gates}).

The two endpoints in~\eqref{eq:window} explain the exponent \(1/5\).
The count yields
\[
B=O_k\bigl(r^{k+1}\log n\,(\log r)^k\bigr),
\]
so we need \(M\) to be at least a large constant times \(tB\) for thinning
to work. The expansion estimate for projection requires \(M\) at most a
small constant times \(n^{k-1}/(r\log n)^{k-2}\). At width three with
\(t=\lceil\Delta n\rceil\), counting costs four powers of \(r\) and
expansion one, giving
\[
r^5(\log n)^2(\log r)^3=O_\Delta(n).
\]
Saving a power of \(r\)
in either estimate would improve the size exponent.

Adding \(\Pr[\mathcal U_r]\) to the right of~\eqref{eq:comparison}
bounds the full acceptance probability. Scott and
Sorkin~\cite[Theorems~10 and~12, \S4.4]{SS} studied unsatisfiability
below the pure literal threshold in a binomial model. Their estimates
for small subformulas apply at any constant clause density.
Section~\ref{sec:cores} explains why the same small contradictions
govern circuit success even when almost every formula is
unsatisfiable. At width three, once \(t=\Omega(n^2/\log n)\), the
polynomial-size branching circuit of Proposition~\ref{prop:dense}
in Section~\ref{sec:dense} succeeds with high probability.

\section{Projecting a small set of clauses}\label{sec:host}

The effect of forgetting a variable depends on which clauses
share it. Under~\eqref{eq:window}, the host \(H\) is a uniform
\(M\)-subset of \(\C\). Given \(H\), we sample a uniform \(t\)-subset
\(A\) of \(H\) and an independent uniform assignment \(x\). Thus
\(A\) is marginally uniform at size \(t\). We treat independent
draws at the end of the comparison.

For \(F\subseteq H\), let \(V(F)\) be its variables and \(\sol(F)\)
its full satisfying assignments. With \(\pi_U\) denoting restriction
to \(U\), the \emph{assignment cylinder}
\[
 X(F,U)=\{x:x|_U\in\pi_U\sol(F)\}
\]
records exactly the constraints that survive projection onto \(U\).

A term \((F,S,c)\), with \(S\subseteq V(F)\), offers \(c\in\R\)
on the positive side if \(F\subseteq A\) and on the negative side
if \(x\in X(F,S)\). The signs refer to the input laws, irrespective
of gate values. For a list \(\mathcal L\) the respective maxima are
\(\mathcal L^+(A)\) and \(\mathcal L^-(x)\). A default term
\((\varnothing,\varnothing,c)\) always offers \(c\) on both sides.

In the opening example, projection onto \(U=\{u_0,v_0,u_1,v_1\}\)
leaves the single constraint \(u_0\vee v_0\vee u_1\vee v_1\).
Deleting either clause restores the all-zero word, so a set
\(J_U\) that preserves the projection of every small \(F\) when
we pass to \(F\cap J_U\) must include both if they occur in \(H\).
They share their only variable outside \(U\). Clauses admitting
a matching to distinct variables outside \(U\) can be satisfied
over every word on \(U\).

To find a common \(J_U\), we need expansion only on an interval
of sizes wide enough to accommodate \(r\) additional clauses.
With \(h=\lceil kr\log n\rceil\), we call \(H\) good if
\begin{equation}\label{eq:expansion}
 |V(F)|\ge |F|+kr\qquad(F\subseteq H,\ h\le |F|\le 2h).
\end{equation}
Smaller clause sets can still be unsatisfiable. The interval
lies well below \(n\), since~\eqref{eq:window} gives
\(r^{2k-1}\le n^{k-1}\), hence \(r\le n^{(k-1)/(2k-1)}\) and \(h=o(n)\).

\begin{lemma}[A common set of clauses]\label{lem:projection}
The host is good except with probability at most \(2^{-3r}\).
In a good host, for every \(|U|\le kr\) there is a set
\(J_U\subseteq H\) of size at most \(h\) such that
\begin{equation}\label{eq:project}
 X(F,U)=X(F\cap J_U,U)\qquad(F\subseteq H,\ |F|\le r).
\end{equation}
\end{lemma}

\begin{proof}
We look for a deficit of available variables before specifying
\(F\). In a good host let \(J_U\) be a smallest minimizer of
\[
 |V(J)\setminus U|-|J|,\qquad J\subseteq H,\quad |J|\le 2h .
\]
The empty set has value zero, and~\eqref{eq:expansion} with
\(|U|\le kr\) gives nonnegative values for sizes \(h\) through
\(2h\). Thus \(|J_U|<h\). For any \(|F|\le r\) and
\(E\subseteq F\setminus J_U\) we have \(|J_U\cup E|<h+r\le2h\),
so comparing \(J_U\) with \(J_U\cup E\) gives
\[
 |V(E)\setminus(U\cup V(J_U))|\ge |E|.
\]
Hall's theorem~\cite{Hall} now matches the clauses of
\(F\setminus J_U\) to distinct variables outside \(U\cup V(J_U)\).
In any solution of \(F\cap J_U\) we can set each matched variable
to satisfy its clause without changing any value on \(U\cup V(J_U)\).
The reverse inclusion follows by deleting clauses. Thus the same
\(J_U\) works for every \(F\).

A violation of~\eqref{eq:expansion} by \(j\) clauses, \(h\le j\le2h\),
confines them to \(v=j+kr\le2j\) variables. A uniform clause lies in a
given set of \(v\) variables with probability
\(\binom vk/\binom nk\le(v/n)^k\). Conditional on the preceding
clauses lying there, sampling without replacement can only lower
this probability.
A union bound over positions and variable sets gives
\[
 \binom Mj\binom nv(v/n)^{kj}
 \le n^{kr}\left(\frac{b_k M h^{k-2}}{n^{k-1}}\right)^j
\]
by \(\binom ab\le(ea/b)^b\) and \(j\le v\le2j\), for a constant
\(b_k\) depending only on \(k\). The upper bound on \(M\) makes
the parenthesis at most \(2^{-5}\) for \(C_0\) large enough.
Since \(n^{kr}\le2^h\), summing over \(j\) gives at most \(2^{-3r}\).
\end{proof}

\section{Counting overlapping witnesses}\label{sec:count}

At a binary gate two child terms offer their scores together on
\(A\) exactly when \(A\) contains their union. Given a good host,
a fixed union of \(\ell\) clauses occurs with probability at most
\(\theta^\ell\), where \(\theta=t/M\). Suppose each list has at most
\(B^r\) terms of size \(r\). For pairs sharing \(r-1\) clauses,
counting the two lists separately gives only
\(B^{2r}\theta^{r+1}=B^{r-1}(B\theta)^{r+1}\). Even for \(B\theta\)
a small constant the factor \(B^{r-1}\) can make the bound useless.
We need to count the second term by the clauses it adds.

The assignment test gives us a way to do this. When many terms
have the same projection onto common variables, each word in
that projection extends to a solution of every term separately.
Each term thus supplies a partial assignment on its remaining
retained variables. When the domains of these partial assignments
are sufficiently spread out, their extensions cover almost the
entire fiber over the word. The following estimate,
related to robust sunflowers~\cite{CKR}, is proved in
Appendix~\ref{sec:coverproof}.

\begin{lemma}[Covering by partial assignments]\label{lem:cover}
Let \(L\ge d\ge1\) be integers. A random prescription \(W\)
assigns one bit to each of at most \(d\) variables. Suppose that
for every set \(I\) of variables,
\(\Pr[I\subseteq\operatorname{dom} W]\le K_0^{-|I|}\), where
\(K_0\ge4096L\). A uniform assignment extends some prescription in
the support of this law with probability at least \(1-2^{-L}\).
\end{lemma}

In a good host we fix one \(J_U\) from Lemma~\ref{lem:projection}
for each \(|U|\le kr\). We write \(\mu\) for uniform measure on
the assignment cube and set
\[
 L=\lceil(4k+20)r\log r\rceil,\qquad
 \gamma=2^{-L},\qquad K=2^{14}L,\qquad B=4(k+1)hK^k .
\]
Here \(\gamma\) is the uncovered fraction allowed by
Lemma~\ref{lem:cover}. Each new clause contributes a factor of
order \(h\) to the count and its variables contribute at most
\(K^k\), accounting for the product in \(B\).

For an ordered list of distinct pairs \((F_i,S_i)\), let
\(E_i=\bigcup_{\ell<i}X(F_\ell,S_\ell)\) be the set of assignments
covered before entry \(i\). We assume that \(F_i\subseteq H\) is satisfiable,
\(|F_i|\le r\), \(S_i\subseteq V(F_i)\), \(F_i\subseteq J_{S_i}\) and
\begin{equation}\label{eq:fresh}
 \mu(X(F_i,U)\setminus E_i)>\gamma
 \qquad\text{for every } U\subsetneq S_i .
\end{equation}

\begingroup
\samepage
The restriction to \emph{proper} projections is essential.
Suppose \(Q,Q'\) differ in one sign on the same \(k\) variables,
disjoint from those of a clause \(C\). With all variables retained,
the list of clause sets and scores is
\[
 (\{C,Q\},2),\qquad (\{C,Q'\},2),\qquad
 (\{C\},1),\qquad (\varnothing,0).
\]
Since \(Q\vee Q'\) is a tautology, the first two cylinders have
union \(E_3=X(\{C\},V(\{C\}))\), exactly the third cylinder.
Yet if \(A\) contains \(C\) and neither \(Q\) nor \(Q'\), deleting
the third term lowers the positive maximum from one to zero.
For every \(U\subsetneq V(\{C\})\), a forgotten bit can satisfy
\(C\), so \(X(\{C\},U)\) is the whole cube and
\(\mu(X(\{C\},U)\setminus E_3)=2^{-k}>\gamma\).
In either of the first two terms, forgetting a bit frees one
clause, leaving at least \(2^{-k}(1-2^{-k})>\gamma\) mass outside
the preceding cylinders. No clause is redundant on the full
variable sets, so the compression in Lemma~\ref{lem:compress}
leaves all three terms intact.
\par
\endgroup

\begin{lemma}[Counting with an overlap]\label{lem:count}
For a fixed set \(P\subseteq H\) of \(p_0\) clauses and \(j\ge0\),
at most \(2^{(k+1)p_0}B^j\) entries have \(|F_i\setminus P|=j\).
In particular at most \(B^j\) entries have \(j\) clauses.
\end{lemma}

\begin{proof}
We group the entries with \(j\) new clauses by \(F_i\cap P\),
\(S_i\cap V(P)\) and \(s=|S_i\setminus V(P)|\). Since \(s\le kj\),
there are at most \(2^{(k+1)p_0}(kj+1)\) classes. A bound of
\(K^s(4h)^j\) per class suffices, as \(kj+1\le(k+1)^j\).

Suppose a class is larger. To apply Lemma~\ref{lem:cover} we
want a common projection with the remaining variables spread out.
The common variables determine which clauses can affect that
projection, so we restrict variables and clauses together. For
sets \(U',T\), let \(m\) count the entries in the class satisfying
\[
 U'\subseteq S_i\setminus V(P),\qquad T\subseteq F_i\setminus P .
\]
To compensate for the loss of entries when we specify a variable
or a clause, we maximize \(mK^{|U'|}(4h)^{|T|}\) over restrictions
with \(m>0\). Even the empty restriction gives the size of the
whole class, so the maximizing pair satisfies
\[
 mK^{|U'|}(4h)^{|T|}>K^s(4h)^j .
\]
In particular \(m>1\), since \(|U'|\le s\) and \(|T|\le j\).
For an entry chosen uniformly among these \(m\), maximality gives
\[
 \Pr[I\subseteq S_i]\le K^{-|I|},\qquad
 \Pr[C\in F_i]\le (4h)^{-1}
\]
for every variable set \(I\) disjoint from \(V(P)\cup U'\) and
every clause \(C\) outside \(P\cup T\). Otherwise adjoining \(I\)
to \(U'\) or \(C\) to \(T\) would increase the weighted count.

The set \(U=U'\cup(S_i\cap V(P))\) is common to these \(m\)
entries. Since \(|J_U|\le h\), the clause bound shows that at
most a quarter of them meet \(J_U\setminus(P\cup T)\).
For every remaining entry,
\[
 F_i\cap J_U=((F_i\cap P)\cup T)\cap J_U .
\]
The right side is fixed, so~\eqref{eq:project} gives the same
projection onto \(U\) for all these entries. If \(|U'|=s\), then
\(S_i=U\) and \(F_i\subseteq J_U\), making the entries identical.
There are at least \(\lceil3m/4\rceil\ge2\) of them, a contradiction.

Thus \(U\) is a proper subset of each remaining \(S_i\). At the
last surviving index \(i_*\), all earlier surviving cylinders lie
in \(E_{i_*}\). Restricting the uniform law to those earlier entries
increases probabilities by at most a factor of four, since there
are at least \(\lceil3m/4\rceil-1\ge m/4\) of them. The chance that
\(S_i\setminus U\) contains any \(a\ge1\) specified variables outside
\(U\) is at most \(4K^{-a}\le(K/4)^{-a}\), and is zero if any
lies in \(V(P)\).

Over a fixed word in the common projection, each earlier entry
admits a solution of \(F_i\) extending the word. Its bits on
\(S_i\setminus U\) give a prescription whose extensions in this
fiber all lie in \(X(F_i,S_i)\). With one such solution per entry,
Lemma~\ref{lem:cover} applies to the resulting law of prescriptions
with \(d=kr\le L\) and \(K_0=K/4=4096L\). The earlier cylinders
therefore miss at most a \(\gamma\)-fraction of each fiber.
Averaging over the words on \(U\) gives
\(\mu(X(F_{i_*},U)\setminus E_{i_*})\le\gamma\),
contrary to~\eqref{eq:fresh}.
\end{proof}

For pairs of size-\(r\) terms sharing \(r-1\) clauses, the second
list contributes at most \(2^{(k+1)r}B\) choices per first term.
The resulting bound \(2^{(k+1)r}(B\theta)^{r+1}\) decays
exponentially in \(r\) for \(B\theta\) small enough in terms of \(k\).

\section{Approximating a monotone real circuit}\label{sec:gates}

The counting argument suggests how to shorten a list without
losing positive offers. If~\eqref{eq:fresh} fails, we can forget
variables at a cost of at most \(\gamma\) in newly covered mass.
With the projection fixed, we can then remove redundant clauses
without any further cost on the assignment side.

\begin{lemma}[Compression]\label{lem:compress}
Given a finite list with a default, satisfiable \(F\subseteq H\),
\(|F|\le r\) and \(S\subseteq V(F)\), one can obtain a list
\(\mathcal L'\) with a default satisfying all the hypotheses of
Lemma~\ref{lem:count} and
\[
 (\mathcal L')^+(A)\ge\mathcal L^+(A)\quad\text{for every } A,\qquad
 \mu\{x:(\mathcal L')^-(x)>\mathcal L^-(x)\}\le 2B^r\gamma .
\]
\end{lemma}

\begin{proof}
Processing the terms in nonincreasing order of score, with ties
broken arbitrarily, ensures that the first stored cylinder
containing \(x\) determines \((\mathcal L')^-(x)\). When we reach
\((F,S,c)\), only assignments outside the union \(E\) of the
cylinders stored so far can contribute new error. If a proper
subset \(U\) of \(S\) satisfies
\(\mu(X(F,U)\setminus E)\le\gamma\), we project onto such a \(U\)
of minimum size. Otherwise \(U=S\). Either way, every proper
subset of \(U\) leaves more than \(\gamma\) mass uncovered.

Among the subsets of \(F\) with the same projection onto \(U\),
let \(F'\) have the fewest clauses, and let \(W=U\cap V(F')\).
The variables in \(U\setminus W\) are free for every subset of
\(F'\). Thus \(X(F',W)=X(F',U)=X(F,U)\), and any further deletion
preserving the projection onto \(W\) would also preserve it on
\(U\). By~\eqref{eq:project} this forces \(F'\subseteq J_W\).
Moreover, equality of the projections onto \(U\) implies
\(X(F',V)=X(F,V)\) for every \(V\subseteq W\). The choice of \(U\)
therefore gives~\eqref{eq:fresh} for every \(V\subsetneq W\).

The new entry is \((F',W,c)\) unless the same pair has already
been stored, necessarily at an equal or higher score. Since
\(F'\subseteq F\), every positive offer is matched or improved,
including the default. On the negative side, a strict increase
at \(x\) must come from the first stored cylinder containing it.
That entry must have used a proper projection, for otherwise the
original term already offered the same score at \(x\). Thus
\(x\in X(F,U)\setminus E\) at insertion. Each stored term accounts
for at most \(\gamma\) error, and Lemma~\ref{lem:count} bounds
their number by \(\sum_{j=0}^r B^j\le2B^r\).
\end{proof}

For a single path clause, forgetting the root \(w\) gives the
whole cube, so clause minimization would leave the empty witness.
The two opening clauses can survive together. Let \(F\) consist
of both clauses and \(U=\{u_0,v_0,u_1,v_1\}\). Suppose the first
two terms test \(u_0\vee v_0\vee u_1\) and \(u_0\vee v_0\vee v_1\),
each retaining all its variables. Every proper projection of
either clause gives the whole cube, and even after the first
term a fraction \(1/8>\gamma\) remains uncovered. Both terms
survive and their cylinders have union \(X(F,U)\).
For the next term \((F,V(F),c)\), forgetting \(w\) thus costs
nothing. Forgetting any variable of \(U\) would admit the all-zero
word on \(U\) for at least one value of \(w\), adding mass at least
\(1/32>\gamma\). Neither clause alone preserves the projection,
so the stored term is \((F,U,c)\).

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Conditional on a good host \(H\), all lists are fixed before
sampling \(A\) or \(x\). They serve only in the proof and require
no computation by the circuit. At each node \(v\) with value
\(G_v\), our two inductive bounds are
\[
 \mathcal L_v^+(A)\ge G_v(A)\quad\text{on }\mathcal U_r^c,
 \qquad
 \mathcal L_v^-(x)\le G_v(H\cap B_x),
\]
each outside its own exceptional set. A union of more than \(r\)
clauses can spoil the first inequality, and compression can spoil
the second. To make both errors small enough to sum over the
circuit, we use
\begin{equation}\label{eq:budgets}
 2^{k+2}B\theta\le2^{-5},\qquad
 B\le r^{2k+3},\qquad 2B^r\gamma\le 2^{-5r}.
\end{equation}
Indeed, \(h=O_k(r\log n)\) and \(K=O_k(r\log r)\) give
\(B=4(k+1)hK^k=O_k(r^{k+1}\log n\,(\log r)^k)\). Since
\(\theta=t/M\), the lower bound on \(M\) in~\eqref{eq:window}
gives the first inequality for \(C_0\) large enough. The others
follow from \(\log n\le r\) and \(L\ge(4k+20)r\log r\).

At a constant leaf the default alone suffices. A clause leaf
has default zero, with the additional term \((\{C\},V(\{C\}),1)\)
if its clause \(C\) belongs to \(H\). These lists are exact on
both sides before compression. At an internal gate \(g\), two
child terms offer their scores together on \(A\) precisely when
their union occurs. Each pair of stored terms therefore gives
the candidate
\[
 (F_1\cup F_2,\ S_1\cup S_2,\ g(c_1,c_2)).
\]
The candidates with satisfiable unions of at most \(r\) clauses
form the list before compression, with a default from the two
child defaults. At every node, including the leaves, the stored
list is the one given by Lemma~\ref{lem:compress}.

On the assignment side the inclusion
\[
 X(F_1\cup F_2,S_1\cup S_2)
 \subseteq X(F_1,S_1)\cap X(F_2,S_2)
\]
can be strict even for stored terms. For example, the first child may have the term \((F,U,c)\) above while
the second tests \(\neg w\vee u_1\vee\neg v_1\) with all three variables
retained. At the assignment
\[
w=u_0=v_0=u_1=0,\qquad v_1=1,
\]
the first test succeeds because the word on \(U\) extends by setting
\(w=1\), whereas the second succeeds with \(w=0\) and forces that value,
so there is no common extension.

The inclusion suffices for the upper bound on the negative
maximum. Every joint solution witnesses both child offers, so
monotonicity bounds the candidate score by \(g\) applied to the
two negative maxima. Compression can raise the maximum above
this bound only on a set of measure at most \(2^{-5r}\)
by~\eqref{eq:budgets}.

On the formula side the union of the two maximizing witnesses
lies in \(A\). Outside \(\mathcal U_r\) it survives whenever it has
at most \(r\) clauses, and compression preserves or improves the
offer. For a pair with \(|F_1|=i\) and \(|F_2\setminus F_1|=j\),
sampling without replacement puts the union in \(A\) with
probability at most \(\theta^{i+j}\). Lemma~\ref{lem:count} gives
at most \(B^i\) first terms and, with \(P=F_1\), at most
\(2^{(k+1)i}B^j\) partners for each. Thus the probability that
\(A\) contains any oversized union at this gate is at most
\[
 \sum_{\substack{0\le i,j\le r\\i+j>r}}
      2^{(k+1)i}(B\theta)^{i+j}
 \le \sum_{\ell>r}(2^{k+2}B\theta)^\ell\le 2^{-5r},
\]
since there are at most \(\ell+1\le2^\ell\) ways to write
\(\ell=i+j\). Outside the union of the respective exceptional sets,
monotonicity propagates the two inequalities in topological order.
Each shared node contributes only once, so for the output list
\(\mathcal L\) the bound of \(2^r\) nodes gives
\begin{align*}
 \Pr[\mathcal L^+(A)<G(A),\ \mathcal U_r^c\mid H]&\le2^{-4r},\\
 \Pr_x[\mathcal L^-(x)>G(H\cap B_x)]&\le2^{-4r}.
\end{align*}

\begingroup
\samepage
Comparing the two tests on the output list costs no further error.
Both reject if every score is below \(z\), and both accept if the
default reaches \(z\). Otherwise the shortest term of score at
least \(z\) has \(j_0\ge1\) clauses, and
\[
 \Pr[\mathcal L^+(A)\ge z\mid H]
 \le \sum_{j=j_0}^r (B\theta)^j
 \le 2^{-kj_0}
 \le \Pr_x[\mathcal L^-(x)\ge z].
\]
The first bound counts terms by Lemma~\ref{lem:count}, and the
second sums the geometric series using~\eqref{eq:budgets}. For
the last bound it suffices that \(x\) agree with one solution of
the shortest term on its at most \(kj_0\) retained variables.
\par
\endgroup
Combining this comparison with the two approximation errors gives
\[
 \Pr[G(A)\ge z,\ \mathcal U_r^c\mid H]
 \le \Pr_x[G(H\cap B_x)\ge z]+2\cdot 2^{-4r}.
\]

Averaging over \emph{all} hosts adds at most \(2^{-3r}\) for bad
ones by Lemma~\ref{lem:projection}. The combined error is
\(2^{-3r}+2\cdot2^{-4r}\le2^{-r}\). For fixed \(x\), conditional
on its cardinality, \(H\cap B_x\) is uniform within \(B_x\).
Adding uniformly chosen unused clauses of \(B_x\) up to size
\(M\le|B_x|\) gives precisely the law of \(D\) by symmetry and
can only increase the output.

For independent draws, conditional on the number \(u\) of distinct
clauses, the presence set is uniform at size \(u\le t\). Since
\eqref{eq:window} still holds with the same \(M,r\), the comparison
at size \(u\) averages to the desired bound. This conditioning
preserves the restriction to \(\mathcal U_r^c\), which could be lost
by padding the positive sample.
\end{proof}

\section{The probability of a small contradiction}\label{sec:cores}

For a sound circuit the comparison in Section~\ref{sec:gates}
leaves only \(\Pr[\mathcal U_r]\) to estimate. A prescribed set
of clauses becomes less likely as its size grows, but each new
variable gives us more ways to label it. The leading contribution
comes from contradictions with the fewest clauses and, subject to
that, the most variables.

\begin{lemma}[Smallest contradictions]\label{lem:trees}
An inclusion-minimal unsatisfiable family of \(j\) clauses has at
most \(j-1\) variables and \(j\ge q=2^k\). On \(n\) variables
there are exactly \((n)_{q-1}\) unsatisfiable families of \(q\)
clauses using \(q-1\) variables.
\end{lemma}

\begin{proof}
The matching argument of Lemma~\ref{lem:projection} also gives
Tarsi's variable bound~\cite{AL}. For a minimal contradiction
\(F\), the minimum of \(|V(J)|-|J|\) over \(J\subseteq F\) is
negative, since otherwise Hall's theorem would match all clauses
to distinct variables and \(F\) would be satisfiable. Comparing
a minimizer \(J\) with its supersets gives a matching for
\(F\setminus J\) outside \(V(J)\). Thus any solution of \(J\)
would extend to \(F\), forcing \(J=F\) by minimality of \(F\).

Each clause excludes a \(1/q\)-fraction of the cube, so \(j\ge q\),
with equality only if the excluded subcubes partition the cube.
On \(q-1\) variables this is the binary tree case of the
deficiency-one classification~\cite[Corollary~2.5.6]{Kullmann}.
For the labelled count we need to recover the root, a variable
fixed in every cell. The fact that the cells outnumber the
variables by exactly one gives a way to find it.

We form a matrix with one row per cell, a column of ones and a
column for each used variable. The variable columns record
\(1\) or \(-1\) for the two fixed values and \(0\) for a free bit.
These entries are conditional means of fair signs given the cell.
Distinct signs remain independent within each cell, so the product
of their conditional means is the conditional mean of their product.
Averaging over the equally likely cells gives zero for each sign
and for each product of distinct signs. Thus the columns are
orthogonal.

With exactly \(q\) columns for \(q\) rows, normalizing the columns
makes the rows orthonormal as well. If \(d_i\) subcubes fix
variable \(i\), the squared norm of a row gives
\[
 \sum_{i\ \text{fixed in the row}}\frac1{d_i}=1-\frac1q.
\]
The reduced denominator \(2^k\) on the right divides the least
common multiple of the \(d_i\)'s on the left. Since \(q=2^k\)
is a prime power and \(d_i\le q\), some variable is fixed in all
\(q\) subcubes. Splitting on that variable gives two partitions
into \(q/2\) subcubes of codimension \(k-1\). In each half the
same column orthogonality allows at most \(q/2-1\) further
variables. Together the halves use \(q-2\), forcing equality
in both halves and disjoint sets of remaining variables.
In particular no second variable could have served as the root.

Induction down to a single cell recovers a complete depth-\(k\)
tree with distinct internal labels. The values of each splitting
variable order its two children. Conversely, any injection
from the \(q-1\) internal nodes to \([n]\) gives the clauses
falsified on the paths. The unique splits recover the injection,
so all \((n)_{q-1}\) labellings give different clause sets.
\end{proof}

Two effects separate the expected number of trees from the optimal
success probability. Several trees may occur in the same formula,
and a circuit may accept a formula containing no tree at all.

\begin{proof}[Proof of Theorem~\ref{thm:optimal}]
By~\eqref{eq:range} the ratio of the upper endpoint
in~\eqref{eq:window} to the lower one is at least \(C/C_0^2\),
so the interval contains an integer \(M\) for \(C\) large enough.
Every sound circuit rejects \(D\), since \(x\) satisfies it.
Theorem~\ref{thm:comparison} therefore gives
\(\Pr[G(A)\ge z,\ \mathcal U_r^c]\le2^{-r}\) for each such circuit
of size at most \(2^r\). Let \(\mathcal T\) be the event that \(A\)
contains a tree from Lemma~\ref{lem:trees}, and write
\[
 \lambda=(n)_{q-1}\frac{(t)_q}{(N)_q},\qquad
 \alpha=t/n^{k-1}.
\]
For distinct clauses the expected number of trees is
\(\lambda=\Theta_k(n^{-1}\alpha^q)\) uniformly for \(t\ge q\).
With independent draws, the probability of seeing a given set of
\(q\) clauses lies between
\[
 \frac{(t)_q}{N^q}(1-q/N)^{t-q}
 \quad\text{and}\quad \frac{(t)_q}{N^q}.
\]
The lower bound counts exactly one occurrence of each clause,
and the upper bound sums over possible positions. Thus the
expectation in this model is \(\lambda(1+O_k(t/N))\).

For a fixed first tree, suppose a second tree contributes \(d\)
new clauses, \(1\le d\le q\). Every ancestor of a shared leaf
carries a variable from the first tree. The maximal subtrees
whose leaves are all new partition the \(d\) new leaves, counting
an isolated leaf as a trivial subtree. A subtree with \(a\)
leaves has \(a-1\) internal nodes, so at most \(d-1\) nodes can
carry new variables. This gives \(O_k(n^{d-1})\) choices for the
second tree. In either model each pair occurs with probability
at most \((t/N)^{q+d}\), so the sum over distinct pairs is
\[
 O_k\left(\lambda\sum_{d=1}^q n^{d-1}(t/N)^d\right)
 =O_k(\lambda/n),
\]
since \(nt/N=O_k(\alpha)=o(1)\). The first two inclusion--exclusion
bounds yield \(\Pr[\mathcal T]=\lambda(1+O_k(1/n))\).

On \(\mathcal U_r\setminus\mathcal T\), a minimal contradiction
of size at most \(r\) either has \(q\) clauses on at most \(q-2\)
variables or has more than \(q\) clauses. The first possibility
contributes \(O_k(n^{q-2}(t/N)^q)=O_k(\lambda/n)\).
For \(q<j\le r\), Lemma~\ref{lem:trees} confines a minimal
contradiction of size \(j\) to \(j-1\) variables. A union bound
over sample positions and variable sets, as in the host estimate,
gives probability at most
\[
 \binom tj\binom n{j-1}\left(\frac{j-1}{n}\right)^{kj}
 \le n^{-1}(b'_k\alpha j^{k-2})^j ,
\]
where a factor \(j\) is absorbed in \((b'_k)^j\). The ratio of
successive upper bounds is \(O_k(\alpha r^{k-2})=o(1)\)
by~\eqref{eq:range}, so their sum is
\(O_k(n^{-1}\alpha^{q+1})=O_k(\lambda\alpha)\).

Splitting the event of acceptance without a tree according to
whether \(\mathcal U_r\) occurs gives, for each such sound circuit,
\[
 \Pr[G(A)\ge z,\ \mathcal T^c]
 \le 2^{-r}+\Pr[\mathcal U_r\setminus\mathcal T]
 \le 2^{-r}+O_k\bigl(\lambda(1/n+\alpha)\bigr).
\]
Since \(\lambda=\Omega_k(n^{-1-(k-1)q})\), increasing \(C\) if
necessary ensures \(2^{-r}\le\lambda/n\). Adding \(\Pr[\mathcal T]\)
gives the upper bound in~\eqref{eq:opt}. Conversely, the OR over
all trees of the ANDs of their \(q\) clause indicators detects
\(\mathcal T\) and is sound at every clause count. With binary
Boolean gates it uses \(O_k(N+n^{q-1})\le2^r\) nodes for the same
choice of \(C\).
\end{proof}

\subsection*{Enlarging the tree test}

At width three with \(t=\lceil\Delta n\rceil\) and fixed
\(\Delta>0\), the bound on acceptance outside \(\mathcal T\)
limits the gain over the seven-variable test to \(O_\Delta(n^{-10})\)
throughout the size range of Theorem~\ref{thm:optimal}, since
\(\lambda=\Theta_\Delta(n^{-9})\) and \(\alpha=\Theta_\Delta(1/n)\).
Eight clauses still suffice for a gain of this order.

In a complete tree of depth three, two siblings at depth two
can share a variable because no path visits both. With five
other distinct labels on the remaining internal nodes, each
path still queries three distinct variables. Any two paths
give different clauses since their answers disagree where they
diverge. Thus the eight clauses form a contradiction on six
variables.

For each six-element subset of \([n]\) we fix one such tree and
write \(Z\) for the number of these trees present in \(A\).
Since \((t)_8/t^8=1+O_\Delta(1/n)\) and
\(p=t/N=(3\Delta/4)n^{-2}(1+O_\Delta(1/n))\), the inclusion estimates
in the proof above give, under either sampling law,
\[
 \mathbb E Z
 =\binom n6 p^8\bigl(1+O_\Delta(1/n)\bigr)
 =\frac{(3\Delta/4)^8}{720}\,n^{-10}\bigl(1+O_\Delta(1/n)\bigr).
\]

For a fixed six-variable tree in this family, any other member
or any seven-variable tree contributes \(d\ge1\) new clauses,
since the supports differ. A variable absent from the first tree
cannot occur above any shared leaf, even if its label is repeated.
The same subtree count therefore allows at most \(d-1\) new
variables. Each pair occurs with probability at most \(p^{8+d}\)
under either law, so the sum over both kinds of pairs is
\[
 O_\Delta\left(n^6p^8\sum_{d=1}^8 n^{d-1}p^d\right)
 =O_\Delta(n^{-12}).
\]
This sum bounds both the overcount in \(\mathbb E Z\) and the loss
from excluding \(\mathcal T\). Adding the \(\binom n6\) conjunctions
to the original test therefore increases its success probability by
\(\Pr[Z\ge1,\mathcal T^c]=\mathbb E Z+O_\Delta(n^{-12})\).
The coefficient \((3\Delta/4)^8/720\) is specific to this choice
of one representative per support. The bounds determine the order
\(\Theta_\Delta(n^{-10})\) of the optimal gain and leave its leading
coefficient open.

Both tree tests have polynomial size. The full allowance of \(2^r\)
nodes permits a search for larger contradictions at any fixed
width \(k\ge3\). For fixed \(0<\rho<k-1\), suppose that
\(q\le t\le n^{k-1-\rho}\) and let
\(r=\lfloor c_k n^{\rho/(2k-1)}/\log n\rfloor\) as in the
introduction. The cutoff \(w_0=\lfloor r/(2\log N)\rfloor\)
allows a single nonuniform monotone Boolean circuit to detect
\(\mathcal U_{w_0}\) within the size bound. The OR of the conjunctions
for all unsatisfiable sets of at most \(w_0\) clauses is sound
and uses \(O(N+w_0^2N^{w_0})\le 2^r\) nodes since \(N^{w_0}\le2^{r/2}\).

For each sound circuit of size at most \(2^r\), the preceding
sum over minimal contradictions, now starting at \(w_0+1\), gives
\[
 \Pr[G(A)\ge z,\ \mathcal U_{w_0}^c]
 \le 2^{-r}+\Pr[\mathcal U_r\setminus\mathcal U_{w_0}]
 \le 2^{-\Omega_{k,\rho}(r)} .
\]
Indeed \(w_0\to\infty\) and, for \(\alpha=t/n^{k-1}\) and \(c_k\le1\),
\(\alpha r^{k-2}\le n^{-\rho(k+1)/(2k-1)}\), so the tail is at most
\(n^{-\Omega_{k,\rho}(w_0)}\) with \(w_0\log n=\Theta_k(r)\).
The test is common to all circuits, with the probability taken
separately for each circuit under the original input law.

\section{The density range}\label{sec:dense}

For any prescribed polynomial size bound, we can take \(r\) to be
a sufficiently large constant multiple of \(\log n\) so that \(2^r\)
exceeds that bound. Theorem~\ref{thm:optimal} then rules out
constant success for sound monotone real circuits of that size whenever
\[
 t=o\left(\frac{n^{k-1}}{(\log n)^{3k-2}(\log\log n)^k}\right).
\]
At width three this excludes \(t=o(n^2/((\log n)^7(\log\log n)^3))\).
At \(t=\Omega(n^2/\log n)\) the branching method of Beame, Karp,
Pitassi and Saks~\cite[Algorithm~A and Theorem~6.3]{BKPS} already
suffices. Branching on logarithmically many variables yields an
unsatisfiable 2-CNF in every branch with high probability.

\begin{proposition}\label{prop:dense}
For fixed \(k\ge3\), if \(t=\Omega(n^{k-1}/(\log n)^{k-2})\),
there are polynomial-size sound monotone Boolean circuits accepting
with probability \(1-o(1)\) under either sampling law
(\(t\le N\) for distinct clauses).
\end{proposition}

\begin{proof}
A fixed set of \(d=\lceil a\log n\rceil\) variables gives \(2^d\)
branches, one per setting. A clause with exactly \(k-2\) variables
in the fixed set reduces to a binary clause in each branch that
falsifies those \(k-2\) literals. The circuit uses just these binary
clauses and accepts if every resulting 2-CNF is unsatisfiable.
A satisfying assignment of the input would satisfy the 2-CNF
in its own branch, proving soundness.

The OR of the input indicators giving rise to \(u\vee v\)
supplies the edges \(\neg u\to v\) and \(\neg v\to u\) in the
implication graph. Mutual reachability of a literal and its
complement forces a contradiction. Otherwise a topological order
of the strongly connected components gives a satisfying assignment,
with each literal true exactly when its component comes later
than its complement's. An implication from a true literal to a
false one and its contrapositive would force a strict cycle in
this order. The usual intermediate-vertex recurrence for transitive
closure uses \(O(n^3)\) binary AND and OR gates per branch, giving
\(O(2^d(N+n^3))\) nodes in all.

If any branch survives, a solution of its 2-CNF together with
the branch values satisfies every input clause with exactly
\(k-2\) variables in the fixed set. For each choice of these
variables and two outside, exactly one choice of signs is
false under a given full assignment.
A single union bound over full assignments thus covers all
branches and gives failure probability at most
\[
 2^n\exp\left(-\frac{t}{N}\binom d{k-2}\binom{n-d}2\right)=o(1).
\]
Indeed the magnitude of the negative exponent is at least a
constant times \(a^{k-2}n\), so \(a\) can be chosen in terms of
\(k\) and the density constant. Sampling without replacement only
decreases the avoidance bound.
\end{proof}

At width three a factor of \((\log n)^6(\log\log n)^3\) separates
the two clause counts. The threshold for constant success in
polynomial size remains open. Even for the \(6n\) clauses of the
opening example we do not know the size needed for constant
success. Almost every such formula is unsatisfiable, yet throughout
the size range of Theorem~\ref{thm:optimal} the optimum is asymptotic
to \((9/2)^8n^{-9}\).

\paragraph{Finite checks.}
On small hosts the accompanying program checks~\eqref{eq:project}
and verifies that compression in Lemma~\ref{lem:compress} never
lowers the positive maximum. For a tolerance of \(\tau\) assignments
it checks that the negative maximum rises on at most
\(\tau|\mathcal L'|\) assignments. The general bound
\(|\mathcal L'|\le2B^r\) follows from Lemma~\ref{lem:count}.
The program tests both gate inequalities in the proof of
Theorem~\ref{thm:comparison} with shared gates and overlapping
witnesses. For Lemma~\ref{lem:trees} it enumerates partitions of
the seven-dimensional cube into eight subcubes of codimension
three and compares those using all seven variables with the tree
labellings. Other finite tests cover the sampling laws, the
branching test in Proposition~\ref{prop:dense}, minimum fragments
and the replacement of signed pairs. The asymptotic estimates,
including the gain from six-variable trees, follow from the proofs.

\newpage
\appendix
\section{Covering by partial assignments}\label{sec:coverproof}

An assignment contains exactly one of the pairs \((v,0),(v,1)\)
for each variable \(v\). The minimum-fragment argument of Park
and Pham~\cite{PP} is easiest to apply when all pairs are sampled
independently. We can impose consistency at the end because no
prescription asks for both values of a variable.

\begin{proof}[Proof of Lemma~\ref{lem:cover}]
We regard a prescription \(W\) as a set of variable--bit pairs
and write \(\mathcal W\) for the support of its law. The probability
that \(W\) contains \(j\) specified distinct pairs is at most
\(K_0^{-j}\), by the hypothesis on their variables if they are
consistent and trivially if two of them conflict. In each trial a
fresh sample \(Y\) contains each pair independently with probability
\(p=256/K_0\).

The aim is to accumulate samples whose union contains a member
of \(\mathcal W\). If \(Y_{\mathrm{past}}\) is the union of the
samples accepted so far, each retained \(W\in\mathcal W\) has
a residual satisfying
\[
 R(W)\subseteq W,\qquad
 W'\subseteq R(W)\cup Y_{\mathrm{past}}
 \quad\text{for some } W'\in\mathcal W .
\]
Initially all prescriptions are retained with \(R(W)=W\).
Allowing \(W'\) to differ from \(W\) gives us a choice of how
to shorten the residual, while \(R(W)\subseteq W\) lets us
bound masses under the original law throughout.

Suppose the residuals have size at most \(b\), initially \(b=d\).
We seek to halve this bound while losing little mass. Any current
residual \(R'\subseteq R(W)\cup Y\) offers a way to shorten
\(R(W)\), since after adding \(Y\) only the fragment
\(T=R'\setminus Y\) is needed. For each retained \(W\) we minimize
\(|T|\) over these choices, breaking ties in a fixed order.
Conditional on the state before the trial, the expected original
mass of retained \(W\) with \(|T|>b/2\) is at most
\begin{equation}\label{eq:fragments}
 \sum_{j>b/2}^{b}\binom bj(pK_0)^{-j}\le 8^{-b}.
\end{equation}
The saving in this estimate comes from recording \(Z=Y\cup T\).
Although \(Z\) may be large, it tells us where to look for \(T\).
Indeed \(R'\subseteq Z\), so there is a first current residual
contained in \(Z\) in the fixed order. It contains all of \(T\).
Otherwise its difference from \(Y\) would be a proper subset of
\(T\), contradicting minimality since \(Z\subseteq R(W)\cup Y\).
For \(|T|=j\) this leaves at most \(\binom bj\) choices for \(T\).
Each recovers \(Y=Z\setminus T\), whose sampling probability is
\(((1-p)/p)^j\) times that of \(Z\), a ratio at most \(p^{-j}\).
Since \(T\subseteq R(W)\subseteq W\), the possible \(W\)'s have
total mass at most \(K_0^{-j}\). Summing over \(Z\) gives
\eqref{eq:fragments}, with \(2^b(pK_0)^{-b/2}=8^{-b}\).

\newpage
As \(b\) decreases, the estimate weakens, so we allow more trials
for the shorter residuals. A trial succeeds if the retained
prescriptions with \(|T|>b/2\) have original mass at most
\(1/(4b)\). By Markov's inequality
and~\eqref{eq:fragments}, the conditional probability of failure
is at most \(4b\,8^{-b}\le2^{-b}\). Thus \(\lceil2L/b\rceil\)
independent trials from the same state all fail with probability
at most
\[
 (2^{-b})^{\lceil2L/b\rceil}\le2^{-2L}.
\]
At the first success we add \(Y\) to the accumulated samples and
discard the prescriptions with large fragments. For each survivor
the new residual \(T\) is a subset of \(R(W)\), and the original
prescription witnessed by \(R'\) lies in
\(T\cup Y\cup Y_{\mathrm{past}}\). Both invariants therefore hold
with the new size bound \(\lfloor b/2\rfloor\).

The positive values of \(b\) form a deterministic sequence ending
at one. Their reciprocals at least double at each step, so
\[
 \sum_b\frac1b\le2,\qquad
 \sum_b\left\lceil\frac{2L}{b}\right\rceil\le4L+d\le5L .
\]
There are at most \(d\) reductions, each using fresh trials. The
conditional failure bound thus gives probability at most
\(d\,2^{-2L}\le2^{-L}\) that any reduction fails. If they all
succeed, the first sum bounds the lost mass by \(\sum_b1/(4b)\le1/2\).
Some prescription then survives with empty residual, so the
accumulated samples contain a member of \(\mathcal W\).

The choice of successful samples depends on earlier trials.
Since the number of trials allotted to each \(b\) is fixed in
advance, we can sample them all independently and include even
the unused ones in the union. This preserves containment and
gives independent pair indicators, each of mean at most
\(5Lp\le1/2\) by the second sum.

We impose consistency one variable at a time. At a variable \(v\),
conditional on all indicators elsewhere, the indicator that the
union contains a prescription is a constant, one of the two
indicators at \(v\), or their OR. These are the only possibilities
because no prescription requires both bits.
Replacing the two indicators at \(v\) by a fair choice of exactly
one bit gives each single pair probability \(1/2\) and their OR
probability one. Each replacement therefore preserves or increases
the success probability, and independent replacements at all
variables give the required uniform assignment.
\end{proof}

\newpage
\small
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}